\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\DeclareUnicodeCharacter{2200}{\ensuremath{\forall}}
\DeclareUnicodeCharacter{2203}{\ensuremath{\exists}}
\DeclareUnicodeCharacter{2227}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{00AC}{\ensuremath{\neg}}
\DeclareUnicodeCharacter{2260}{\ensuremath{\ne}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
  pdfauthor={Peter Graham},
  pdftitle={A palindromic substitution subshift not generated by class P}]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\title{A palindromic substitution subshift not generated by class P}
\author{Peter Graham\\ \small\url{https://orcid.org/0009-0007-8493-1505}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a primitive substitution on five letters whose subshift contains arbitrarily long palindromes but is not generated by any primitive substitution in class P on the same letters.
Class P consists of the substitutions $a\mapsto pq_a$, where $p$ and all the $q_a$ are palindromes; we also exclude the form $a\mapsto q_ap$.
This answers a question of Hof, Knill and Simon in the negative.
The language of the example is also that of $e(t)$, where the infinite word $t$ is fixed by a substitution $h$, and $h$ and $e$ send every letter to a palindrome.
Labb\'e had given a counterexample to a later version of the question, about a single fixed word.
The theorem is proved in Lean.

This work has not yet been reviewed by experts. The proofs, Lean formalization and text were produced by AI models from OpenAI and Anthropic, working under the author's direction.
\end{abstract}

\section{Introduction}

A substitution $f$ replaces each letter $a$ by a word $f(a)$.
It is \emph{primitive} if for some $n\ge1$ every $f^n(a)$ contains every letter, \emph{nonerasing} if no $f(a)$ is empty, and in \emph{class P} if there are palindromes $p$ and $q_a$, possibly empty, with $f(a)=pq_a$ for every letter $a$.
Hof, Knill and Simon~\cite{HKS} introduced this class, showed that the subshift $X_S$ of a primitive substitution $S$ in class P is \emph{palindromic}, that is, contains arbitrarily long palindromes, and proposed adding the substitutions $f(a)=q_ap$.
They wrote: ``We do not know whether all palindromic $X_S$ arise from substitutions that are in this extended class P.''
We give a palindromic $X_s$, on five letters, that arises from no primitive substitution on those letters in the extended class.
Thus the subshift of a primitive substitution can contain arbitrarily long palindromes even when no primitive substitution of this palindromic form on the same letters generates it.

Let $A=\{0,1,u,v,d\}$. For a substitution $f$ on $A$, let $L(f)$ be the set of factors (contiguous subwords) of the words $f^n(a)$, and let $X_f$ be the set of two-sided sequences whose finite factors all lie in $L(f)$.
Hof, Knill and Simon define the subshift by letter-by-letter limits of translates of a sequence $z$ whose right half $z_0z_1z_2\cdots$ is fixed by a power of the substitution. With $(Tz)_j=z_{j+1}$, the next statement shows that the two definitions agree.

\begin{proposition}\label{prop:limits}
Let $f$ be a primitive substitution on $A$, and let $z$ be a two-sided sequence whose right half is fixed by a positive power of $f$. Then $X_f$ is the set of limits of $T^{n_i}z$ with $n_i\to\infty$.
\end{proposition}

Call $f$ and $g$ \emph{conjugate} if there is a word $c$, possibly empty, with $cf(a)=g(a)c$ for all $a$, or with $f(a)c=cg(a)$ for all~$a$. Our example is the substitution $s$ on $A$ given by
\begin{gather*}
s(0)=(uvvu)^5\,000\,(uvvu)^5\,0110,\qquad s(1)=(dvd)^4\,111\,(dvd)^4\,0110,\\
s(u)=0,\qquad s(v)=1,\qquad s(d)=10 .
\end{gather*}

\pagebreak
\begin{theorem}\label{thm:main}
\textup{(a)} The substitution $s$ is primitive, $X_s\ne\emptyset$, and every $x\in X_s$ contains arbitrarily long palindromes.

\textup{(b)} No primitive substitution $f$ on $A$ in the extended class P satisfies $X_f=X_s$.

\textup{(c)} If $f$ is a nonerasing substitution on $A$ and some $f^m$ with $m\ge1$ is conjugate to a substitution in the extended class P, then $L(f)\ne L(s)$ and $X_f\ne X_s$.

\textup{(d)} If a nonerasing $f$ in the extended class P maps $L(s)$ into itself, then $|f(a)|=1$ for all $a\in A$.
\end{theorem}

We read ``arise from'' as $X_f=X_S$ for a primitive substitution $f$ in the extended class on the same letters. By Proposition~\ref{prop:limits}, parts (a) and (b) then answer the question in the negative.
Part (c) excludes more substitutions, and (d) is the step behind (b) and (c).

Allouche, Baake, Cassaigne and Damanik~\cite{ABCD} answered the question positively for periodic sequences. Tan~\cite[Theorem~4.1]{Tan} took it to ask for a substitution in class P with the same language, and found one in the case of two letters.
Blondin Mass\'e and Labb\'e conjectured instead that every palindromic fixed point of a primitive substitution is fixed by a substitution, other than the identity, that is conjugate to one in class P~\cite{Lab08,Lab14}.
Labb\'e~\cite{Lab14} gave a counterexample on three letters, but Harju, Vesti and Zamboni~\cite{HVZ} observed that a substitution in class P generates the subshift of Labb\'e's word, so that the original question remained.
Labb\'e and Pelantov\'a~\cite{LP} proved the fixed-point version for marked substitutions, and Mas\'akov\'a, Pelantov\'a and Starosta~\cite{MPS} for substitutions fixing a coding of a nondegenerate symmetric exchange of three intervals.

Harju, Vesti and Zamboni also relaxed the question. They proved that if a word of finite palindromic defect is the image under a morphism of a fixed point of a primitive substitution, then it is $\psi(\omega)$, where $\psi$ is conjugate to a morphism in class P and $\omega$ is fixed by a primitive substitution conjugate to one in class P.
Labb\'e and Pelantov\'a state a version without the condition on the defect, which compares languages and not words.
We leave open whether every palindromic image of a fixed point of a primitive substitution has the language of such a word $\psi(\omega)$, and the original question for three, four or more than five letters.
Labb\'e and Pelantov\'a~\cite{LP} note that no word was known for which their version holds and Tan's fails. For nonerasing substitutions on $A$, the word fixed by $s^2$ in Proposition~\ref{prop:words} is one: it has the language of $e(t)$, where $h$ fixes $t$ and all images of letters under $h$ and $e$ are palindromes, but by part~(c) no such substitution in class P has its language.

\section{Idea of the proof}

This section is an outline; the complete proofs of Theorem~\ref{thm:main} and Propositions~\ref{prop:limits} and~\ref{prop:words} are in Lean.
The next proposition describes $L(s)$ by one fixed word, as in Tan's version, and by substitutions that send every letter to a palindrome. The proof uses the second description.
Let $a$ and $b$ be two new letters. On $\{0,1,a,b\}$, let $h(0)=10a^5\,000\,a^5\,01$, $h(1)=10b^4\,111\,b^4\,01$, $h(a)=1001$ and $h(b)=10101$, and let $e(0)=0$, $e(1)=1$, $e(a)=uvvu$ and $e(b)=dvd$.

\begin{proposition}\label{prop:words}
The substitution $s^2$ fixes a right-infinite word beginning with $0$ whose set of factors is $L(s)$.
The images of all letters under $h$ and $e$ are palindromes, and $h$ fixes a right-infinite word $t$ such that the set of factors of $e(t)$ is $L(s)$.
\end{proposition}

For words $w$ on $\{0,1,a,b\}$ we have $10\,s(e(w))=e(h(w))\,10$, so $L(s)$ consists of the factors of the palindromes $e(h^n(l))$, where $l$ is a letter.
Nearby letters determine how a sequence is cut into words $h(l)$, or into words $e(l)$, by a rule unchanged by reflection. So $X_s$ has finitely many reflection-symmetric sequences up to translation.

Let $f$ be as in (d), with some $f(l)$ longer than one letter. We may assume that $f(l)=pq_l$ for all $l$, since if $f(l)=q_lp$, then $l\mapsto pq_l$ also maps $L(s)$ into itself. Up to translation, $f$ maps symmetric sequences in $X_s$ to such sequences, so, again up to translation, some power $f^i$ with $i\ge1$ fixes one of them, $z=e(y)$, and $h$ fixes~$y$.
So, for every multiple $m$ of $i$, $z$ is cut along $y$ both into words $f^m(e(h^k(l)))$ and into words $e(h^{n+k}(l))$, for all $k,n\ge0$. Letters have uniform frequencies in $L(s)$, so on long words $f$ and $h$ multiply lengths asymptotically by constants $\lambda,\rho>1$. We fix a large $k$, and then choose a multiple $m\ge1$ of $i$ and an $n\ge1$ with $\lambda^m/\rho^n$ close to $1$. Then for each $l$ the two words have nearly equal lengths, relative to their size.
The main step is to show that these lengths are equal. Both cuts have nearly the same axis of symmetry, and each $l$ occurs doubled in $y$ at bounded distance from it, which gives nearly coinciding squares in $z$. Repetitions in $L(s)$ have bounded exponents, so these squares have equal half-lengths. The matrix of letter counts of $h$ is invertible, so the lengths are also equal for $k=0$.

It remains to pass from lengths to words. Let $p_0$ be empty and $p_{j+1}=f(p_j)p$. By induction, $f^m(w)p_m$ begins with $p_m$ for every word $w$, and is a palindrome if $w$ is one. For $k=0$ the lengths agree, so by symmetry the cut into words $e(h^n(l))$ lies $|p_m|/2$ to the right of the cut into words $f^m(e(l))$ everywhere, and $|p_m|$ is even. Let $r$ be the first half of $p_m$, and let $g$ be the substitution on $A$ with $rg(l)=f^m(l)r$ for all $l$, a conjugate of $f^m$. Then $g(e(l))=e(h^n(l))$ for all $l$.
For $P=e(h^{n-1}(0))$ and $Q=e(h^{n-1}(1))$ this gives $g(uvvu)=QPPQ$ and $g(dvd)=QPQPQ$.
Since $PQ$ is not a proper power, the first equation gives $g(v)=P$. Since $P$ and $Q$ have equally many letters when $d$ is counted twice, the second then gives $g(v)=Q$. But $P\ne Q$.
In (b) and (c), equality would make $f$, or the conjugate of $f^m$ in (c), map $L(s)$ into itself. By (d), $f$, or that conjugate and hence $f$, would send letters to letters, so $L(f)$ would have no word longer than one letter, contrary to~(a).

\section{Formal verification}

Theorem~\ref{thm:main} is \texttt{Challenge.main} in the \href{https://github.com/6/clank-lab/tree/class-p-subshift-v1/results/class-p-subshift}{accompanying Lean~4 project}:
{\footnotesize
\begin{verbatim}
theorem main :
  (Primitive s ∧ (Subshift s).Nonempty ∧ ∀ x ∈ Subshift s, Palindromic x) ∧
  (¬ ∃ f, Primitive f ∧ ExtendedClassP f ∧ Subshift f = Subshift s) ∧
  (∀ f g m, Nonerasing f → 0 < m → Conjugate (iterate f m) g → ExtendedClassP g →
    Language f ≠ Language s ∧ Subshift f ≠ Subshift s) ∧
  (∀ f, Nonerasing f → ExtendedClassP f →
    (∀ w ∈ Language s, w.flatMap f ∈ Language s) → ∀ a, (f a).length = 1)
\end{verbatim}
}
\noindent
Here \texttt{Language f}, \texttt{Subshift f} and \texttt{w.flatMap f} are $L(f)$, $X_f$ and $f(w)$.
Propositions~\ref{prop:limits} and~\ref{prop:words} are \texttt{limits} and \texttt{fixed\_words} in the same project. The proofs use only the standard axioms \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\end{document}